\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,array,booktabs,microtype,needspace}
\usepackage[letterpaper,left=.92in,right=.92in,top=.80in,bottom=.80in]{geometry}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Total eight-coloring of four-colorable graphs of maximum degree at most six},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfkeywords={total coloring conjecture, four-colorable graphs, K5-minor-free graphs, maximum degree six, independent transversals}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\A}{\mathcal A}
\newcommand{\ct}{\chi^{\prime\prime}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\title{\bfseries Total eight-coloring of four-colorable graphs\\of maximum degree at most six}
\author{Peiwei Wu\thanks{\href{https://orcid.org/0009-0008-3096-1669}{ORCID 0009-0008-3096-1669}.}\qquad
Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}}.
\href{https://orcid.org/0009-0009-2486-2485}{ORCID 0009-0009-2486-2485}.}}
\date{Version 2.0.2, 5 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Every finite simple four-colorable graph of maximum degree at most six admits a total coloring with at most eight colors. The bound is attained by $K_{6,6}$. Together with the four-colorability of $K_5$-minor-free graphs and the known bounds in the other degree ranges, this recovers the Total Coloring Conjecture for that class, including all planar graphs.
The proof starts with an extremal partial six-edge-coloring. If every distance-two chord of a selected odd cycle of length at least five could obstruct a Kempe exchange, the chords form a single companion cycle whose rotation can be fixed first. In the resulting independent transversal problem, two full spoke matchings from a pentagon to pentagons with the source palette admit a local recoloring that gains two colored edges. These two arguments remove the subdivision and minor restrictions of earlier proofs. The eight-color theorem is formalized in Lean~4.
\end{abstract}

\section{Introduction}
A total coloring assigns colors to the vertices and edges of a graph so that adjacent vertices, distinct edges with a common endpoint, and each edge and its endpoints have distinct colors. Write \(\ct(G)\) for the least number of colors in such a coloring. The Total Coloring Conjecture of Behzad and Vizing asserts that \(\ct(G)\leq\Delta(G)+2\) for every finite simple graph. The conjecture holds through maximum degree three~\cite{rosenfeld} and, by Kostochka's theorems, in degrees four and five~\cite{kostochka}. At degree six, Chang, Jing, Wang and Wu proved the eight-color bound when the maximum average degree is less than \(23/5\)~\cite{chang}.

For four-colorable graphs, a proper \(\Delta(G)\)-edge-coloring suffices to give a total coloring with \(\Delta(G)+2\) colors~\cite[Theorem~4.7]{cw}. Even a three-colorable graph of maximum degree six may fail to have a six-edge-coloring. The \(6\)-regular graph \(K_{3,3,3}\) has \(27\) edges on nine vertices. Each matching has size at most four, so six matchings cover at most \(24\) edges. We allow some edges to remain uncolored and use the freedom to move them before completing the total coloring.

\begin{theorem}\label{thm:main}
Let \(G\) be a finite simple graph with \(\chi(G)\leq4\) and \(\Delta(G)\leq6\). Then \(\ct(G)\leq8\).
\end{theorem}

The bound is sharp. In a total seven-coloring of \(K_{6,6}\), every color would occur exactly once at each vertex, either on the vertex or on an incident edge. The edges of any fixed color cover equally many vertices on both sides. Hence the numbers of vertices assigned that color on the two sides would also be equal. For a color used on a vertex this forces two adjacent vertices of that color.

The all-degree results for planar graphs and for \(K_5\)-minor-free graphs appeared, respectively, in~\cite[Corollary~1.2]{planar} and~\cite[Corollary~1.2]{k5}. Both now follow from Theorem~\ref{thm:main} in degree six.

\begin{corollary}\label{cor:consequences}
Every finite simple \(K_5\)-minor-free graph \(G\) satisfies \(\ct(G)\leq\Delta(G)+2\). In particular, the Total Coloring Conjecture holds for every finite simple planar graph.
\end{corollary}
\begin{proof}
By Wagner's structure theorem~\cite{wagner}, \(G\) is a subgraph of a graph obtained by gluing planar graphs and copies of the Wagner graph along cliques of order at most three. Each planar piece is four-colorable by the Four Color Theorem~\cite{rsst}, and the cubic Wagner graph is greedily four-colorable. At each gluing, permute the four colors on one piece to agree on the common clique. Restrict the resulting coloring to~\(G\).
If \(\Delta(G)=6\), Theorem~\ref{thm:main} now gives \(\ct(G)\leq8=\Delta(G)+2\). The bounds of Rosenfeld and Kostochka cover \(\Delta(G)\leq5\)~\cite{rosenfeld,kostochka}, and Yang and Wu proved the conjectured bound for \(K_5\)-minor-free graphs with \(\Delta(G)\geq7\)~\cite{yw}. Every planar graph is \(K_5\)-minor-free.
\end{proof}
The degree-six bound applies to four-colorable graphs on any surface or with any crossing bound. For a \(1\)-planar graph, four-colorability requires a separate check. For example, \(K_5\) has a drawing with one crossing and has chromatic number five.

For maximal planar graphs of maximum degree at most six, Zhu obtained the eight-color bound using matching decompositions of triangulations~\cite{zhu}. Our earlier marked-rotation proofs used the absence of a \(K_{3,3}\)-subdivision~\cite{planar}, the exclusion of a \(K_5\) minor~\cite{k5}, or the absence of two vertex-disjoint \(K_{3,3}\)-subdivisions~\cite{surface}. Two steps of that method used these structural restrictions. A chord between the two neighbors of a chosen site could spoil a later Kempe exchange. Five edges of a single color between pentagons could also exceed the bound used to find an independent transversal. Section~\ref{sec:clean} resolves the first problem by preparing the cycles simultaneously. Sections~\ref{sec:forks} and~\ref{sec:count} show that an excess at a pentagon forces two full directions, at least one of which leads to a longer cycle.

\section{The partial-coloring construction}\label{sec:base}
All graphs below are finite and simple. If \(\Delta(G)<6\), adjoin a disjoint star \(K_{1,6}\) and restrict the final coloring to~\(G\). Start with a proper partial edge-coloring~\(C\) in colors \(1,\dots,6\). Maximize the number of colored edges, then maximize the six color-class sizes in lexicographic order. Call an uncolored edge a \emph{blank}. At each vertex reserve a different missing color for each incident blank. This is possible because the degree is at most six. The partial coloring and its reservations form a \emph{ranked scheme}.

For a blank \(xy\), let \(a\) be reserved at \(x\) and \(b\) at \(y\). Maximality forces \(a\ne b\). It also puts \(x\) and \(y\) in the same \(a,b\)-alternating component, since otherwise exchanging \(a,b\) in the component of \(x\) would allow \(xy\) to be colored \(b\). The component is an even path. Closing it with \(xy\) gives a selected odd cycle, called its \emph{rim}, with palette \(\{a,b\}\). No exterior edge of either color meets the rim. A \emph{rotation} moves the blank to any rim edge and alternates \(a,b\) along the remaining path in either order.

Two disjointness properties follow from maximality of the number of colored edges. Distinct rims are edge-disjoint, and rims whose palettes meet are vertex-disjoint~\cite[Lemma~2.1]{planar}. Arbitrary simultaneous rotations preserve the color-class sizes and, after retagging the blanks, the selected rims as unoriented cycles~\cite[Lemma~3.1]{planar}. Now choose a ranked scheme minimizing the number of selected triangles. This extra minimality makes each selected triangle vertex-disjoint from every other rim and forces all four colors outside its palette to occur on exterior edges at each of its vertices~\cite[Lemma~3.2]{planar}.

Call the colors in \(S=\{1,2,3,4\}\) \emph{protected}. A rim with one protected palette color is a \emph{single}, and one with two is a \emph{double}. The protected reservations at the ends of a rotated blank are its \emph{marks}. A single can place its mark at any site, and a double can place its two marks at adjacent sites in either order. A placement is \emph{compatible} if each vertex receives at most one mark and the sites marked with each color form an independent set in~\(G\).

To see why compatible marks suffice, retain the edges colored in \(S\) and let \(Q\) consist of the blanks and the edges of colors \(5,6\). At a vertex \(v\) carrying \(j\in\{0,1\}\) protected marks, each blank end with an unprotected reservation rules out a different one of \(5,6\). Thus \(d_Q(v)\leq2+j\). Give each vertex of degree three in \(Q\) its protected mark and color the remaining vertices from a proper vertex four-coloring of \(G\) on \(\{5,6,7,8\}\). Proposition~2.2 of~\cite{planar} shows that the edges of \(Q\) can then be list-colored from \(\{5,6,7,8\}\) avoiding their endpoint colors.

\section{Simultaneous preparation of the long rims}\label{sec:clean}
To eliminate a selected triangle, we will exchange two colors on an alternating component. The exchange must not turn a longer rim into a new triangle. Fix distinct active colors \(p,h\), and consider a rim \(D\) of length at least five containing exactly one of them, say \(r\). Write \(r'\) for the other active color and \(c\) for the second color of \(D\). For consecutive sites \(v,u,w\), rotate \(D\) to make \(uv\) blank, with \(r\) reserved at \(u\), \(c\) at \(v\), and \(uw\) colored \(c\). Call the choice at \(u\) \emph{clean} if \(vw\) is absent or carries neither active color after all preparations. The chord \(vw\), if present, can never acquire \(r\). No fixed \(r\)-edge meets \(D\), and every other moving rim carrying \(r\) is vertex-disjoint from \(D\).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:ready}
In a \(K_5\)-free graph, all the rims to be prepared admit simultaneous clean choices.
\end{lemma}
\begin{proof}
Freeze all rims except those to be prepared. For each active color \(s\in\{p,h\}\), form a graph~\(H_s\) from all edges of the moving rims carrying~\(s\) in their palette, together with the fixed edges colored~\(s\). The moving rims carrying~\(s\) are vertex-disjoint, no fixed \(s\)-edge touches any of them, and the fixed \(s\)-edges form a matching. Hence the nontrivial components of~\(H_s\) are whole moving cycles and isolated fixed edges, and every edge that can carry~\(s\) after preparation lies in~\(H_s\).

Write \(D=(x_i)_{i\in\mathbb Z/n}\) and let \(r\) be its active color. If some pair \(x_{i-1}x_{i+1}\) is absent from \(H_{r'}\), the site \(x_i\) is clean for every choice of rotations on the other rims. Fix a rotation at one such site on every rim that has one. On each remaining rim \(D\), all \(n\) pairs belong to \(H_{r'}\). Since \(n\) is odd, taking steps of two traverses a single cycle through all \(n\) vertices. Its two edges at each vertex already exhaust the degree bound in \(H_{r'}\). It is therefore an entire component, a moving rim \(E\) on \(V(D)\). For \(n=5\) the two edge-disjoint pentagons \(D,E\) would form \(K_5\). Thus \(n\geq7\).

For example, when \(n=7\), the cyclic orders of \(D\) and \(E\), written in the indices of \(D\), are
\[
 (0,1,2,3,4,5,6) \qquad\text{and}\qquad (0,2,4,6,1,3,5).
\]
The neighbors of \(x_2\) on \(E\) are \(x_0,x_4\). In general the two neighbors of any site on \(E\) differ by four in the indexing of \(D\). Since \(4\not\equiv\pm1\pmod n\) for \(n\geq7\), their pair is never an edge of \(D\). At vertices of \(E\), the only edges in \(H_r\) are the edges of \(D\). Every site on \(E\) is therefore universally clean, and its rotation was fixed in the first pass.

In that rotation, the \(r'\)-edges of \(E\) form a matching of size \((n-1)/2\). Each remaining edge of \(E\) is blank or has a color outside \(\{p,h\}\). Choose a site on \(D\) opposite one of those edges. Its cleanliness depends only on the already fixed rotation of \(E\), so these choices can be made simultaneously on all remaining rims.
\end{proof}

\begin{proposition}\label{prop:tri}
In a triangle-minimal ranked scheme on a \(K_5\)-free graph of maximum degree at most six, every protected rim has length at least five.
\end{proposition}
\begin{proof}
Suppose a selected triangle \(T\) has a protected color \(p\). Write \(q\) for its other color and choose \(h\in\{5,6\}\setminus\{q\}\), so \(p<h\). Prepare the long rims containing exactly one of \(p,h\) by Lemma~\ref{lem:ready}. Delete the edges of \(T\) from the subgraph of colors \(p,h\). Its maximum degree is two, and each of the three vertices of \(T\) now has degree one, from its exterior \(h\)-edge. Thus some path component \(K\) contains exactly one vertex \(x\) of \(T\), since its three vertices cannot all be paired as path endpoints. Rotate \(T=xyz\) to leave \(xy\) blank, with \(p\) reserved at \(x\), \(q\) at \(y\), \(xz\) colored \(q\), and \(yz\) colored \(p\). The component \(K\) is still an entire \(p,h\)-component starting at \(x\) with an \(h\)-edge. Isolation of \(T\) preserves every long-rim preparation.

Switch \(p,h\) on \(K\), exchanging their reservations at its vertices as well. An odd-length path would gain one edge of the earlier color \(p\), contrary to ranked maximality. The path therefore has even length and the ranks are preserved. The blank \(xy\) no longer selects a triangle. Its \(q\)-exit at \(x\) goes to \(z\), the new reservation at \(x\) is \(h\), and \(yz\) still has color \(p\).

Consider the blanks that previously selected long rims. A palette disjoint from \(\{p,h\}\) keeps its two exit edges. For the palette \(\{p,h\}\), both ends lie in the same alternating component, whose path survives the exchange. For a prepared blank \(uv\), the reservation \(c\) at \(v\) and the \(c\)-edge \(uw\) survive. A triangle would require \(vw\) to carry the new reservation at \(u\), one of \(p,h\). Cleanliness excludes this, since the switch preserves membership in \(\{p,h\}\). Thus no long blank becomes triangular and the total number of selected triangles decreases, a contradiction.
\end{proof}

\section{Five spokes in two directions}\label{sec:forks}
Choose an inclusion-minimal incompatible family \(\A\), if one exists. It consists of singles and doubles of length at least five by Proposition~\ref{prop:tri}. A \emph{contact} is a common site of two rims. A \emph{genuine link} joins sites on distinct rims sharing a protected color \(a\). Its hue \(h<a\) lies outside every rim palette at its endpoints~\cite[Lemma~4.1]{planar}.

A contact with an \(h\)-bearing rim excludes \(h\)-links there and at both cyclic neighbors. Contacts with distinct \(h\)-bearing rims lie at cyclic distance at least three~\cite[Lemma~4.2]{planar}. If all but at most one site send genuine \(h\)-links, all those links end on one equal-palette rim~\cite[Lemma~4.3]{planar}. Two links of the same hue between equal-palette rims cannot have consecutive endpoints on both rims~\cite[Lemma~4.4(1)]{planar}. These properties follow from rotations and extremality.

The conflict graph \(J\) of~\cite[\S6]{planar} has a part for each single \(U\in\A\). A vertex \((U,x)\) represents giving \(U\)'s mark to site \(x\). Two options in distinct parts are adjacent if their sites coincide, if a double forbids the pair, or if their terminals are joined by a trace. A trace alternates external matching edges with prescribed internal pairs. From a single option it starts along a genuine link. If that link reaches an equal-palette single, the trace ends there. Several descriptions of the same conflict give one edge of \(J\).

For a single of protected color \(a\), each direction \(h\in S\setminus\{a\}\) accounts for at most one ordinary conflict at a site, by contact with an \(h\)-bearing single or by a trace starting along an \(h\)-link. Each double forbids at most two pairs in total, using options on singles that meet it~\cite[Theorem~5.3]{planar}. The reduction in~\cite[Theorem~6.3 and Lemma~7.1]{planar} gives \(\Delta(J)\leq3\) and extends any independent transversal of \(J\) to compatible marks on \(\A\). Here an independent transversal chooses one option from every part with no conflict between chosen options. These results apply to our minimal family once Proposition~\ref{prop:tri} supplies the lower bound on rim lengths. Section~\ref{sec:count} gives the required density bound for \(J\).

\begin{lemma}\label{lem:support}
Suppose a pentagonal single~\(U\) of~\(\A\) meets no double of~\(\A\). In at least one of its three directions, at most three sites support a contact or a genuine link in~\(\A\).
\end{lemma}
\begin{proof}
Write \(a\) for the protected color of \(U\). In direction \(h\), count the sites of \(U\) meeting an \(h\)-bearing single or sending an \(h\)-link to a rim of \(\A\) bearing \(a\). Sites of different types can neither coincide nor be consecutive. Any four sites of a pentagon induce a connected subgraph, so if at least four sites are supported, they all have the same type. In the contact case all contacts are with one single, since two different \(h\)-bearing rims would require sites at distance at least three. In the link case all links go to one equal-palette rim by~\cite[Lemma~4.3]{planar}. This target is a single, and at each endpoint it is the unique rim carrying \(a\).

By minimality, fix compatible marks on \(\A\setminus\{U\}\). In a direction with at least four supported sites, the target's single mark blocks at most one site of \(U\), by contact or by the matching of \(h\)-links. If all three directions had support at least four, at most three sites would be blocked, leaving a choice for \(U\).
\end{proof}

Lemma~\ref{lem:support} leaves room for five incidences in each of two directions. When both come from links ending on pentagons, the local configuration itself admits an improvement of the partial coloring.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:fork}
A single pentagon in an extremal scheme cannot have full five-spoke matchings in two distinct link colors to equal-palette pentagons, whether their targets coincide or are distinct.
\end{lemma}
\begin{proof}
Rename the common rim colors \(0,1\) and the two link colors \(2,3\). Index the source \(U_i\) in cyclic order by \(i\in\mathbb Z/5\). Equal-palette rims are vertex-disjoint, so only the two targets can coincide. By~\cite[Lemma~4.4(1)]{planar}, each spoke bijection sends consecutive sites to nonconsecutive sites of the target. The nonconsecutive pairs of a pentagon form a \(5\)-cycle. Hence each bijection has the form \(i\mapsto t\pm2i\pmod5\).

Label the first target \(V\) so the first spokes are \(U_iV_{2i}\). If the second target \(W\) is distinct, label it independently so the second spokes are \(U_iW_{2i}\). On a shared target the second bijection cannot have coefficient \(-2\), since \(2i=t-2i\pmod5\) has a solution and the two spokes there would be the same edge. The second spokes are therefore \(U_iV_{2i+s}\) with \(s\ne0\). Reversing both cyclic labelings identifies \(s\) with \(-s\), leaving the cases \(s=1,2\).

\begin{table}[ht]
\centering
\caption{Local edge colors for Lemma~\ref{lem:fork}. Each block lists the colors in order \(i=0,\dots,4\). A hyphen within a block denotes a blank edge.}\label{tab:cert}
\smallskip
\begin{tabular}{@{}l*{5}{>{\ttfamily}c}@{}}
\toprule
Configuration & \(U_iU_{i+1}\) & \(V_iV_{i+1}\) & \(W_iW_{i+1}\) & {\normalfont First spokes} & {\normalfont Second spokes}\\
\midrule
Distinct & 32302 & 01202 & 13013 & 10121 & 010-3\\
Shared, \(s=1\) & 01213 & 31012 & \textnormal{--} & 12302 & 23030\\
Shared, \(s=2\) & 01232 & 20321 & \textnormal{--} & 32011 & 13300\\
\bottomrule
\end{tabular}
\end{table}

Keep every other edge fixed, including any additional chord between displayed vertices. Neither rim color occurs on an exterior edge at any local vertex. Each spoke color is also free of exterior conflicts wherever its original spoke is incident. On a shared target all four colors are therefore available throughout \(U\cup V\). For distinct targets the available sets include \(\{0,1,2,3\}\) on \(U\), \(\{0,1,2\}\) on \(V\), and \(\{0,1,3\}\) on \(W\).

In each row of Table~\ref{tab:cert}, the incident colored entries at every vertex are distinct and belong to these sets. For example, the rim edges at \(U_0\) in the first row carry \(2,3\) and its spokes carry \(1,0\). That row leaves one of the \(25\) edges blank, at \(U_3W_1\), where originally there were three blanks in all. Each shared-target row colors all \(20\) edges, originally with two blanks. Every row thus gains two colored edges, contradicting maximality.
\end{proof}

\section{Degree count and conclusion}\label{sec:count}
The independent transversal theorem of~\cite[Theorem~7.4]{planar} asks for \(3N-e\geq9r\) on each induced union of \(r\) parts, where \(N\) and \(e\) count its vertices and edges. Equivalently, a part of size \(n\) has an allowance of \(6n-18\) in the degree sum. Only pentagons can exceed their allowance. A heptagon, even at degree three at every site, has three units to spare.
\begin{proposition}\label{prop:density}
For every nonempty union of \(r\) parts of~\(J\), its induced subgraph with \(N\) vertices and \(e\) edges satisfies \(2e\leq 6N-18r\).
\end{proposition}
\begin{proof}
Work in the specified induced union. Let \(U\) be a pentagon of protected color \(a\). If two doubles of \(\A\) met \(U\), their palettes would be two-element subsets of \(S\setminus\{a\}\) and would share a color. Their contact sites would have to be at cyclic distance at least three on \(U\). Hence at most one double meets \(U\). If it does, a contact excludes links of its two hues at three consecutive sites, and no single of either hue can meet \(U\). The third hue contributes at most five incidences. Each of the double's two possible forbidden pairs contributes at most one incidence on \(U\), since the ends of a conflict lie in distinct parts. The total is at most \(2+2+5+2=11\).

Now suppose \(U\) avoids all doubles. Assign each incidence counted in the induced union to one witnessing direction. By Lemma~\ref{lem:support}, the only counts exceeding twelve in total are \(5,5,3\), up to order. In either full direction the five sites all contact one single or all send links to one equal-palette single, by the proof of Lemma~\ref{lem:support}. In the link case each trace ends at this target. In both cases the target belongs to the induced union because its five conflicts are counted there.

A full contact direction cannot end on a pentagon. The two edge-disjoint \(5\)-cycles would occupy the same five vertices and form \(K_5\), which four-colorability excludes. If both full directions ended on pentagons, both would be link directions, contradicting Lemma~\ref{lem:fork}. Charge the one unit of excess from \(U\) to a longer target along one full direction.

Group the charges at a receiving rim \(V\) of length \(n\geq7\) by their direction on \(V\). In a link direction \(h\), the unique \(h\)-edge at a receiving site leads to a unique source bearing \(V\)'s protected color. For a contact, the reverse direction is the source's protected color, and only one rim bearing that color can pass through the site. A contact also excludes a link in the same direction. Thus different pentagons charging \(V\) in one direction use disjoint sets of five sites. The three directions together receive at most \(3\lfloor n/5\rfloor\) units. This is at most \(3n-18\), with equality at \(n=7\). For \(n\geq8\) the inequality follows from \(n/5\leq n-6\).

Let \(s\) count the pentagons and \(\ell\) the longer parts in the union, and let \(L\) be the sum of the longer lengths. The pentagons contribute at most \(12s+3L-18\ell\) to the degree sum after allowing for all excess units. The longer parts contribute at most \(3L\) since \(\Delta(J)\leq3\). Thus
\[
 2e\leq12s+6L-18\ell=6N-18r,
 \qquad N=5s+L,\quad r=s+\ell .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take a triangle-minimal ranked scheme. Four-colorability excludes~\(K_5\), so Proposition~\ref{prop:tri} applies. If a minimal incompatible family~\(\A\) existed, its conflict graph~\(J\) would satisfy Proposition~\ref{prop:density}, giving \(3N-e\geq 9r\) on every nonempty union of \(r\) parts. The subcubic independent transversal theorem~\cite[Theorem~7.4]{planar} then yields an independent transversal of~\(J\) (for a family with no singles, take the empty transversal). The simultaneous Boolean extension~\cite[Theorem~6.3]{planar} contradicts incompatibility in either case. Thus compatible marks exist on the full family of rims, and the construction of Section~\ref{sec:base} produces a proper total eight-coloring of~\(G\).
\end{proof}

\section*{Verification}
In Lean~4, \texttt{FourColorableTotal.\allowbreak totalEight} bounds the chromatic number of the total graph on vertices and unordered edges by eight under Mathlib's hypotheses \(G.\mathrm{maxDegree}\leq6\) and \(G.\mathrm{Colorable}\,4\). The equivalent \texttt{FourColorableTotal.\allowbreak explicitEight} asserts the existence of vertex and edge maps into \(\mathrm{Fin}\,8\) satisfying all three properness conditions. Corollary~\ref{cor:consequences} uses Theorem~\ref{thm:main} and the cited results.

For Lemma~\ref{lem:ready} the formal proof follows three step-two chords \(x_0x_2,x_2x_4,x_4x_6\) onto one companion, where \(x_0x_4\) is absent from \(H_r\) and makes \(x_2\) universally clean. The kernel also checks Lemma~\ref{lem:support}, the recolorings of Table~\ref{tab:cert} in the ambient graph, and Proposition~\ref{prop:density}.

The Lean~4.35.0 proof archive (Mathlib \texttt{56a00585}) and kernel transcript are archived on Zenodo (\mbox{\doi{10.5281/zenodo.24837865}}). All 126 project modules were rebuilt from source and checked with \texttt{leanchecker}, including a \texttt{-{}-fresh} replay of the endpoint and its full import closure in an empty kernel; both endpoints use only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Independent enumeration verified all 100 distinct-target and 40 shared-target labeled layouts for Table~\ref{tab:cert}.

\needspace{7\baselineskip}
\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng developed the marked-rotation framework and asked whether its degree-six bound extended to all four-colorable graphs. They identified odd-cycle squares and five-spoke pentagon pairs as the remaining obstructions and supplied the pentagon support and distinct-target recoloring ideas. Both authors reviewed the mathematical arguments, audited the formal theorem statements and their scope, and take responsibility for the paper. Qian Peng handles correspondence.

Under the authors' direction, OpenAI Codex developed the simultaneous preparation and shared-target recoloring arguments, assembled the density proof, formalized the general-graph deductions in Lean~4, ran the finite and kernel checks, and drafted and revised the manuscript. Google Gemini assisted with independent manuscript review and \LaTeX{} editing.

\end{document}